\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,headheight=15pt,headsep=14pt,footskip=29pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,booktabs,xcolor,fancyhdr}
\definecolor{deep}{HTML}{155469}
\definecolor{muted}{HTML}{43535D}
\usepackage[colorlinks,allcolors=deep,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Deterministic Single-Source Shortest Paths with Negative Integer Weights},pdfauthor={Xuerui Li},pdfsubject={MSC 2020: 05C85, 68R10, 68W40},pdfkeywords={shortest paths, directed graphs, integer weights, deterministic algorithms}}
\allowdisplaybreaks[1]
\renewcommand{\subsectionmark}[1]{}
\newtheorem{mainthm}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}

\newcommand{\topic}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\division}[2]{\clearpage\phantomsection\addcontentsline{toc}{part}{#1: #2}\noindent{\large\bfseries\color{deep}#1\quad #2}\par\smallskip\hrule\medskip}
\newcommand{\up}{\operatorname{up}_2}
\newcommand{\dn}{\operatorname{down}_2}
\newcommand{\EE}{\mathcal E}
\newcommand{\ind}[1]{\mathbf 1_{\{#1\}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\title{Deterministic Single-Source Shortest Paths\\with Negative Integer Weights}
\author{Xuerui Li}
\date{1 January 2027}
\begin{document}
\thispagestyle{plain}
\makeatletter
\begin{center}
{\LARGE\@title\par}\vspace{.7em}{\large\@author\par}\vspace{.25em}{\small\@date\par}
\end{center}
\makeatother
\begin{abstract}
We give a deterministic algorithm for exact single-source shortest paths in directed graphs with polynomially bounded integer weights and no negative cycle. On a word RAM its worst-case running time is
\[
 O\!\left(n+m\,\frac{\log^2 n\,\log\log n}{\log\log\log n}\right).
\]
Within a scaling round the algorithm decreases a uniform surcharge in small steps. Two nonnegative path lengths let it identify, before each local computation, the parts of an ordered decomposition that must be read. The cost of reading unnecessary parts is bounded by changes in the hop counts of optimal walks. An online rule chooses when to rebuild the decomposition. The analysis averages over prefixes of one fixed decomposition and requires no relation between successive decompositions.
\end{abstract}

\section{Introduction}\label{intro}
Let $G$ be a directed multigraph with $n$ vertices, $m$ arcs, source $s$ and integer arc weights $\omega$. Parallel arcs, loops, isolated vertices and ties are allowed. We assume that there is no negative cycle anywhere in $G$. We report the distance to every vertex, using $+\infty$ for unreachable vertices. All logarithms are binary; bounds with iterated logarithms are stated for sufficiently large arguments.

\begin{mainthm}[Polynomial integer weights]\label{main}
For every fixed $c\ge 0$, if $|\omega_e|\le n^c$, the distances and a shortest-path tree on the reachable vertices can be computed deterministically in worst-case time
\[
 O_c\!\left(n+m\,\frac{\log^2 n\,\log\log n}{\log\log\log n}\right).
\]
For $m\ge n-1$ this is $o(m\log^2 n\log\log n)$ uniformly in the density and the allowed weights.
\end{mainthm}

The additive term is necessary for explicit output: keep just one arc and add isolated vertices. The algorithm does not test the no-negative-cycle promise. In particular, it is not a procedure for distinguishing a very negative distance from an unbounded one.

\topic{Where the saving comes from}
A nonnegative reweighting obtained at the end of one step almost works for the next. This does not by itself tell us which pieces of a decomposition to inspect: following a walk with small reduced cost may take a long time in the length used to order the pieces. We keep both quantities. A single nonnegative search then suffices to select pieces, and a second, implicit comparison with the next optimum bounds the cost of false positives.

\subsection{Scope and related work}\label{scope}
Write $L_n=\log n$, $u_n=\log L_n$ and $v_n=\log u_n$. The distinction between a promise on cycles, the representation of a weight and the guarantee on the running time matters for this problem.

\begin{table}[ht]
\centering\small\renewcommand{\arraystretch}{1.35}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Result & Setting & Time bound \\
\midrule
Duong \cite[Thm.~1.1]{duong} & Integer, deterministic & $O((m+nu_n)L_n^3)$ \\
Liu \cite[Thm.~1]{liu} & Real, Las Vegas & $O(n+mL_n^3)$ \\
Liu \cite[Thm.~1]{liu}, $m=\Omega(n^2)$ & Real, Las Vegas & $O(mL_n)$ \\
Liu \cite[Thm.~2]{liu}, $m\ge n^{1+\epsilon}$ & Real, deterministic & $O_\epsilon(mL_n^3/(u_nv_n))$ \\
Theorem~\ref{main} & Integer, deterministic & $O_c(n+mL_n^2u_n/v_n)$ \\
\bottomrule
\end{tabular*}
\caption{Selected upper bounds. Integer weights are specialized to fixed polynomial magnitude; $\epsilon>0$ is fixed. The last row assumes no negative cycle. The other rows also handle negative cycles under their respective output conventions.}
\label{comparison}
\end{table}

Bernstein, Nanongkai and Wulff-Nilsen \cite{bnw} combined weight scaling and directed graph decomposition. Li, Mowry and Rao \cite{lmr} developed size-sensitive low-diameter decompositions. Deterministic approaches include path covers \cite{hjs} and padded decompositions \cite{li,duong}. Chacc's research note \cite{chacc} describes an ordered overlap construction with an expected-time analysis. Our starting point is the question of how to order local relaxations while paying only for the copies that are actually used. We give the construction and its deterministic cost analysis below; we do not call a randomized decomposition algorithm.

Liu \cite[Thms.~1--3 and App.~A]{liu} permits arbitrary real weights using addition and comparison on real registers, and returns a reachable simple negative cycle with a path to it when necessary. The general deterministic bound there is
\[
 n\exp\!\big(O(L_n^{2/3})\big)+m\exp\!\big(O(L_n^{1/3})\big).
\]
On the common promised integer inputs with $m\ge n^{1+\epsilon}$, the ratio of our displayed time expression to the deterministic expression in Table~\ref{comparison} is $O(u_n^2/L_n)=o(1)$. This is a comparison of upper bounds, not a lower bound on another algorithm. For dense graphs Liu's randomized bound is smaller than ours. The repeated-query result of \cite[Cor.~1.1]{liu} concerns a fixed nonnegative real graph; it is not a consequence of Theorem~\ref{main}. We make no claim of optimality.

\subsection{Technical overview}
The graph used in a scaling round has constant degree and $P$ vertices. Write $L=\lceil\log(2P)\rceil$, $u=\lceil\log(2L)\rceil$. One round needs only a feasible potential, not a shortest-path tree. Its cost will be $O(PLu/\log(2u))$.

\topic{A fixed batch of steps}
We start with nonnegative prices $r$ and subtract $j/f$ per arc at step $j$. The integer $f$ is a small power of $u$, rounded down to a power of two. All local problems remain fixed within the batch. For a walk with $k$ arcs the price is an affine function of $j$ with slope $-k/f$. Thus the minimum hop count among cheapest walks can only increase. We will charge work to this increase, separately at every vertex of every local problem.

\topic{Two clocks}
The first clock is the $r$-length of a walk. The second is its excess over the preceding optimum at its endpoint, measured at the preceding prices. Both have nonnegative increments. In a block of the first clock we propagate just the second clock to decide which vertices to include. The search can reach far beyond the block. A walk causing a false positive must nevertheless be nearly optimal at the new prices, so a long such walk forces a large hop count at the following step.

\topic{When to rebuild}
A step far from the start of a batch pays a larger coefficient on the hop increase. We average the normalized cumulative costs of prefixes of lengths $1,2,4,\ldots$. The reciprocal prefix lengths cancel that coefficient. We take the first prefix certified to be cheap, commit the resulting potential, and rebuild. No prediction of the next optimum is needed.

\topic{How to read only a window}
The decomposition orders vertex--time pairs. A pair is assigned to a small-diameter set, but the order can change many times at one vertex. We store short periodic descriptions at several frequencies. Choosing one interval per frequency, with the cost of the next finer problem as a weight, controls both the work inside a window and the multiplicity of recursive requests. In particular, the weights used by the stopping rule are available before the first step.

\begin{figure}[ht]
\centering\small
\setlength{\tabcolsep}{6pt}
\begin{tabular}{ccc}
Spatial cuts (\S\ref{cuts}) & $\longrightarrow$ & Threshold selection (\S\ref{thresholds})\\[2pt]
 & & $\downarrow$\\[2pt]
Window oracle (\S\ref{windows}) & $\longleftarrow$ & Periodic descriptions (\S\ref{beats})\\[2pt]
$\downarrow$ & & \\
Block closure (\S\ref{block}) & $\longleftarrow$ & Two clocks (\S\ref{clocks})\\[2pt]
$\downarrow$ & & \\
Online stopping (\S\ref{stop}) & $\longrightarrow$ & Scaling and recovery (\S\ref{scaling})
\end{tabular}
\caption{Dependencies of the proof. Part I uses the interface of Section~\ref{interface}. Part II constructs that interface without expanding the full order.}
\end{figure}

\begingroup
\small
\linespread{1}\selectfont
\setlength{\parskip}{0pt}
\tableofcontents
\endgroup

\division{Part I}{The shortest-path algorithm}

\section{Scaling and recovery}\label{scaling}
Let $W=\max(\{1\}\cup\{|\omega_e|:e\in E\})$ and $W_-=\max(\{1\}\cup\{-\omega_e:e\in E\})$. We use a word RAM as specified in Appendix~\ref{model}. For an arc $xy$ write $\nabla p(xy)=p(x)-p(y)$. A potential for prices $c$ is a function $p$ with $c+\nabla p\ge0$. The sum of the added terms on a walk depends only on its endpoints.

\topic{Reducing the degree}
Counting-sort the arcs by the two endpoints and keep a minimum-weight representative of each parallel class. Delete loops, which are nonnegative by hypothesis. Set aside isolated vertices; if the source is isolated we are done. At each remaining vertex make one slot per incident arc end. Link its slots in a directed zero-weight cycle, omitting the cycle for one slot. Attach each retained arc to its two slots. A walk can move between any slots of the same vertex for free, and projection deletes only zero-cost moves. The resulting graph has constant degree and $P\le 2\min(m,n^2)$ vertices. Preprocessing and output cost $O(n+m)$. We use any slot of the source. Bounded $P$ can be handled directly.

Write $\up x$ and $\dn x$ for rounding a positive number up and down to powers of two. Set
\[
 Q=\up P,\qquad L=\lceil\log(2P)\rceil,\qquad
 u=\lceil\log(2L)\rceil,\qquad B=PLu.
\]

\begin{mainthm}[One round]\label{round}
Suppose that $q$ is integral, $-3\le q_e\le4P$, and $q(C)\ge |C|$ on every nonempty closed walk $C$, where $|C|$ counts arcs. On the constant-degree graph an integer potential for $q$ with values in $[-3P,0]$ can be found in deterministic time $O(B/\log(2u))$.
\end{mainthm}

\begin{proposition}[Reduction to one round]\label{outer}
Given Theorem~\ref{round}, the time for the original problem is
\[
 O\!\left(n+m+PL+\frac{PLu}{\log(2u)}\log(2PW_-)\right).
\]
\end{proposition}
\begin{proof}
Take the least power of two $J_0>4P$ and set $a=\up\max(1,J_0W_-/4)$. Start with $\pi=0$. While $a>1$, make the following update, with the first two expressions evaluated arcwise:
\[
 R=J_0\omega+\nabla\pi,\qquad
 q=\min(4P,\lceil R/a\rceil+1),\qquad
 \pi\gets\pi+a\,p_q,\qquad a\gets a/2,
\]
where $p_q$ is the output of Theorem~\ref{round}.

The invariant $R\ge-4a$ gives $q\ge-3$. On a simple cycle with no capped arc, the sum of the rounded terms before adding one per arc is nonnegative. A simple cycle containing a capped arc has price at least $4P-3(|C|-1)\ge |C|$. Decompose a closed walk into simple cycles. The update is legal and the new residual is at least $R-aq>-2a$, proving the invariant at the halved scale.

At exit $R\ge-4$. Mark the four offsets $t$ modulo $J_0$ at each vertex $v$ for which $(\pi(v)+t)\bmod J_0$ is one of the last four residues. Since $J_0>4P$, an unmarked offset remains. With this offset put
\[
 p(v)=\left\lfloor\frac{\pi(v)+t}{J_0}\right\rfloor,\qquad
 b_v=(\pi(v)+t)\bmod J_0.
\]
Then $J_0(\omega+\nabla p)(xy)=R_{xy}-b_x+b_y\ge 1-J_0$. Divisibility by $J_0$ gives nonnegativity. Run binary-heap Dijkstra once and add $p(v)-p(s)$ to each finite answer. To obtain a tree in the original graph, search from $s$ on tight arcs between finite-distance vertices, retaining the first entering arc at each discovery. Every shortest path is tight, so the search spans the reachable vertices even with zero-weight cycles.

The number of rounds is $O(\log(2PW_-))$. All offsets can be marked in $O(P)$ time, and the final heap search costs $O(PL)$. The sum of the scales $a$ is $O(PW_-)$, so $|\pi|,|R|=O(P^2W)$ and finite original distances are $O(PW)$ in magnitude.
\end{proof}

\section{The window interface}\label{interface}
The lengths $\ell_e$ in this section are nonnegative integers with $\ell(C)\ge |C|$ on nonempty closed walks. They order the computation; they need not be the prices being optimized. A set has \emph{weak diameter} at most $d$ if every ordered pair in it can be connected by a walk of length at most $d$ in the full graph. The walk need not stay in the set.

For each $D=1,2,4,\ldots,Q$, an implicit table associates an event to every pair $(v,t)$ with integer $0\le t<D$. Events are totally ordered, with ties allowed between pairs. Repeat the table periodically, comparing period numbers first. The requirements are as follows.
\begin{enumerate}
\item Events are nondecreasing in time at each vertex. The event at $(y,t')$ is no earlier than that at $(x,t)$ if $xy$ is an arc and $t'\ge t+\ell_{xy}$.
\item All members of an event point to the same host, either a singleton or a set of weak diameter at most $8D$. For each nonsingleton host we request a single induced problem on the union of the vertices assigned to it. It is harmless to include additional members of the host.
\item The table at $D$ serves the requests made by the table at $2D$. Call these induced vertex sets the \emph{parent domains} $X$ at $D$. At $Q$ there is just one parent domain, the full graph. At $D=1$ all events have singleton hosts and make no further requests.
\end{enumerate}
Let $p_{vD}$ be the number of parent domains at $D$ containing $v$, or one if the number is zero. We call a triple $(D,X,v)$ with $v\in X$ a parent copy.

\begin{lemma}[Static window lemma]\label{static}
In time and space $O(PL(1+\log u)^3)$ one can construct the requests, short descriptions of the tables and positive integers $A_{vD},E_{vD}$ satisfying
\begin{equation}\label{mass}
 \sum_{D,v}p_{vD}A_{vD}=O(PL(1+\log u)^3),\qquad
 \EE:=\sum_{D,v}p_{vD}E_{vD}=O(B),\qquad E_{vD}/D\le A_{vD}.
\end{equation}
For any selected parent copies at one scale and a common window of $w'$ consecutive integer times, one can enumerate a partition into constant-event segments with host pointers. The time and number of records are $O(A_{vD}+w'E_{vD}/D)$ per selected copy, plus $O(P)$ once for the batch. There is no need to compute globally comparable event numbers.
\end{lemma}

Part II proves the lemma. The distinction between $A$ and $E$ is essential. We can afford to scan the descriptions repeatedly, but cannot afford to enumerate even one full period at every vertex in every batch of steps.

\section{Two nonnegative clocks}\label{clocks}
Put $f=\dn(u^{1/16})$ and $\delta=1/f$. Assume $f$ is sufficiently large. For the finite remaining range of $P$, Bellman--Ford from zero initial labels suffices for Theorem~\ref{round}. At the start of a batch we have a potential $a$ for $q+\mu$, where $\mu\in[0,3]$ is a multiple of $\delta$. Initially $a=0$ and $\mu=3$. Freeze
\[
 r=q+\mu+\nabla a\ge0,\qquad \ell=\lfloor2r\rfloor,\qquad c_j=r-j\delta .
\]
We have $\ell(C)>2r(C)-|C|\ge |C|$. Construct the tables for $\ell$ once. All domains, prices $r$, and tables stay fixed in this batch. Step $j$ uses $1\le j\le\sqrt f$ and $j\delta\le\mu$.

For each $X$, let $d_j(v)$ be the minimum $c_j$-price of a walk to $v$ starting at any vertex of $X$ and staying inside $X$. Include the empty walk. Let $k_j(v)$ be the fewest arcs among minimizers. Thus $d_0=k_0=0$. Compute the domains in order of increasing $D$ at each step. A completed domain supplies a potential $d_j$ to the next scale.

\begin{lemma}[Hop variation]\label{hops}
At scale $D$ put $H=64D$. Then $k_j\le H$, including for one hypothetical step beyond the batch, and
\begin{equation}\label{hopmono}
 \delta k_{j-1}\le d_{j-1}-d_j\le \delta k_j .
\end{equation}
Consequently $k_j$ is nondecreasing and $\sum_j(k_{j+1}-k_{j-1})\le2H$ pointwise in a fixed batch.
\end{lemma}
\begin{proof}
For a nonroot domain the two directions between any two members have full-graph $\ell$-length at most $16D$ each. Concatenation bounds the combined number of arcs by $32D$. Since $2r_e<\ell_e+1$, each direction has $r$-length at most $32D$. Close a nonpositive $c_j$-walk by such a return. The resulting closed walk has average $c_j$-price at least one, or at least $1-\delta\ge1/2$ for the hypothetical step. This proves the bound. At the root use simplicity of a minimizer, since every nonempty closed walk has positive price. Evaluating each of two consecutive minimizing walks at the other price gives \eqref{hopmono}. The sum now telescopes.
\end{proof}

At a given step write $d^-=d_{j-1}$, $k^-=k_{j-1}$ and $J_v=k_{j+1}(v)-k^-_v$. The $r$-lengths of the old and new minimizers with the specified tie rule are
\[
 T_v^0=d^-_v+(j-1)\delta k^-_v,\qquad T_v=d_j(v)+j\delta k_j(v).
\]
By \eqref{hopmono}, $0\le T_v^0\le T_v\le j\delta H$. Every prefix of a cheapest, fewest-arc walk satisfies the same two optimality criteria at its endpoint, by replacement.

For any $k$-arc walk $R$ in $X$ ending at $v$ define
\[
 T=r(R),\qquad S=c_{j-1}(R)-d^-_v,\qquad
 y=c_j(R)-d^-_v+\delta k^-_v .
\]
The clock $T$ increases by $r_e$ and the clock $S$ increases by $c_{j-1}+\nabla d^-\ge0$. Its initial value at a start vertex $x$ is $-d^-(x)\ge0$. Direct subtraction gives
\begin{equation}\label{clock}
 T-T^0_v=S+(j-1)\delta(k-k^-_v),\qquad y=S-\delta(k-k^-_v).
\end{equation}
In particular $(j-1)y=jS-T+T^0_v$. A new minimizing walk has $y\le0$ by replaying the old one. Hence it satisfies $jS\le T-T^0_v$. This last inequality is the test we can use without knowing $d_j$.

\section{Selecting and solving a block}\label{block}
At scale $D$ set $w=D/f^3$. Process the blocks $[b,b+w)$ with $b=iw$ for $i=0,\ldots,64jf^2$, including the block starting at the upper endpoint $j\delta H$. In each $X$ start with $z_v=0$. All finite labels are prices of walks, and labels only decrease. A tight arc for the snapshot $z$ satisfies $z_y=z_x+c_j(xy)$.

\topic{One step, in increasing order of $D$}
For each block perform the following operations simultaneously across the domains at that scale, keeping the domains disjoint.
\begin{enumerate}
\item In each $X$, run breadth-first search from all vertices with $z=0$ on tight arcs. Use the fewest-arc tight walk so found at each reached vertex. The candidate entries are the empty walks and each found walk extended by one arbitrary arc of $X$.
\item Keep entries whose actual $T$ belongs to $[b,b+w)$. Only then take separate minima of $S$ and $c_j$-price at each endpoint. The search depth and snapshot label determine both clocks of each entry by \eqref{clock}.
\item For $j=1$ select every vertex. Otherwise propagate the entry $S$ values in all of $X$ with nonnegative arc lengths $c_{j-1}+\nabla d^-$. Write $s_v$ for the resulting minimum. Discard values above $b+w$ as infinite, rather than rounding them down. Select $v$ precisely when
\begin{equation}\label{test}
 j s_v\le b+w-T^0_v .
\end{equation}
Do not use the old snapshot as a source of this search. Do not remove intermediate vertices before the search.
\item Build the segment graph described below on selected vertices only. Initialize every segment at its vertex's minimum of the snapshot and the surviving entry prices. Close these labels under the segment arcs with prices $c_j$ on physical arcs. For each vertex replace $z$ by the minimum of its old label and its segment answers. Count the selected $E_{vD}$ once per copy for this block.
\end{enumerate}
At the end of the scale set $d_j=z$ and run the tight breadth-first search once more to obtain $k_j$. Retain the potential $d_j$ for use in the next scale. A temporary label not reachable by a tight walk from a zero label need not generate any entry.

\subsection{The segment graph}\label{segment}
Read the table in the integer interval $[\lfloor2b\rfloor,\lceil2(b+w)\rceil)$. At each selected vertex connect consecutive segments by forward waiting arcs of price zero. For a physical arc $xy$ with both ends selected and a tail segment starting at $t$, connect it to the segment at $y$ containing $t+\ell_{xy}$ if that time is in the interval. Give this arc price $c_j(xy)$. Two pointers per physical arc suffice since the lists are ordered.

All arcs are nondecreasing in the conceptual order. A strongly connected component therefore lies in a single event. Its host supplies a feasible potential for the physical arcs inside the component, already computed at the preceding scale. On a singleton use zero. Waiting arcs see identical values at their ends. Conversely, an actual traversal starting at clock $T$ obeys
\[
 \lfloor 2(T+r_{xy})\rfloor\ge\lfloor2T\rfloor+\ell_{xy}.
\]
The left endpoint of the tail segment is at most $\lfloor 2T\rfloor$. The graph can therefore reach the desired head segment, waiting forward if necessary, whenever both clock values are in the block. Seeding every segment can advance an offer in the conceptual order, but cannot invent a physical walk: projecting all waiting arcs away preserves the price.

\begin{lemma}[Completeness of the selection]\label{complete}
After the block $[b,b+w)$ every vertex with $T_v<b+w$ has its correct label.
\end{lemma}
\begin{proof}
Induct over blocks, with the claim for times below zero vacuous. On a cheapest fewest-arc walk all prefix times are nondecreasing. Every prefix with time below $b$ is already labeled correctly, and the start of such a prefix has label zero. These prefixes are tight. The breadth-first search recovers the correct number of arcs to their endpoints: a shorter tight walk would violate the tie rule.

Consider the first vertex of the walk in the current block. It has an entry with the correct price, time and excess, either by extension from the preceding prefix or from the empty walk. On each subsequent prefix in the block the propagated minimum is at most the true excess, which passes \eqref{test} by \eqref{clock}. At $j=1$ selection is automatic. The segment graph propagates the price along the entire portion in the block. Every computed label comes from a walk, so none can beat the correct price. This also proves that the final tight search returns the required hop counts.
\end{proof}

\subsection{Bounding false positives}
Let $Z_{jXv}$ be the total real width of the blocks selecting $v$ in $X$ at step $j$.
\begin{lemma}[Selected width]\label{width}
We have $Z_{1Xv}\le\delta H+w$. For $j\ge2$,
\begin{equation}\label{zbound}
 Z_{jXv}\le 2j\delta J_v+5w.
\end{equation}
\end{lemma}
\begin{proof}
The first bound counts all blocks. A finite propagated minimum witnessing selection at $j\ge2$ comes from an actual walk of some $k$ arcs. Its first clock may overshoot the block, but $T\ge b$ since the entry was tested before taking minima and the continuation has nonnegative $r$-length. By \eqref{test} and \eqref{clock},
\[
 (j-1)y=jS-T+T_v^0\le w,\qquad
 (j-1)\delta(k-k^-_v)\ge\frac{(j-1)(b-T^0_v)-w}{j}.
\]
Replaying the walk one step later and using \eqref{hopmono} twice gives
\[
 d^-_v-2\delta k_{j+1}(v)\le d_{j+1}(v)
 \le d^-_v-\delta k^-_v+y-\delta k.
\]
Thus $k-k^-_v\le 2J_v+w/((j-1)\delta)$. Substitution and $S\ge0$ give
\[
 T_v^0-w\le b\le T_v^0+2j\delta J_v+3w .
\]
Adding one block width proves \eqref{zbound}. The algorithm never reads $J_v$.
\end{proof}

\subsection{Linear work per expanded block}
Let $N_b$ count the segments across the batch of domains for this block and scale. The graph has $O(N_b)$ arcs by bounded degree. First reweight by $d^-$ and multiply by $f$. A physical arc now has integer price
\[
 f(c_j+\nabla d^-)=f(c_{j-1}+\nabla d^-)-1\ge -1 .
\]
Waiting arcs still cost zero. An initial price $\zeta$ at $v$ becomes $f(\zeta-d^-_v)$.

In a strong component, $f(p_{\rm host}-d^-)$ is a feasible integer potential. Compress its distinct values to consecutive ranks in increasing order. An upward difference can only shrink. A strictly downward difference retains a drop of at least one, sufficient because all arc prices are at least $-1$. Shift the maximum rank in each component to zero, then subtract the sum of the sizes of all preceding components in a topological order. Every intercomponent arc now sees a drop of at least one. The combined potential has span at most $N_b$, and the ranks are computed by sorting all component--value pairs together.

All physical labels are at least $d_j$, so after the first transformation they are at least $-H$ by \eqref{hopmono}. Each initial price is nonpositive before transformation, hence at most $(j-1)H$ afterwards. Retain only strict decreases. Subtracting the combined potential puts all keys in an integer interval of length $O(N_b+fD)$. Bucket Dijkstra therefore closes all labels in this time, including zero arcs, by processing the current bucket until empty. Undo both transformations. The excess search uses integer buckets after multiplication by $f$, with range $O(fD)$.

The integer interval has length at most $2w+2$, with the extra slots paid by $E_{vD}/D\le A_{vD}$. With one common radix sort and one bucket allocation for the whole scale, the block costs
\begin{equation}\label{blockcost}
 O\!\left(P+fD+\sum_X\sum_{v\in X} A_{vD}
      +\frac{w}{D}\sum_X\sum_{v\ {\rm selected\ in}\ X} E_{vD}\right).
\end{equation}
Membership lists filter the constant-degree adjacency lists. Scanning the copies, the tight searches and all clearing are covered by the first three terms. In particular the $P$ term is not charged separately to each domain.

\section{Choosing the batch length online}\label{stop}
Define the variable work at step $j$ by
\[
 W_j=\sum_{D,X,v\in X} E_{vD}\, Z_{jXv}/D.
\]
The sum of selected weights over its blocks is exactly $f^3W_j$. This integer is observed as the step runs.

\begin{lemma}[Prefix average]\label{average}
For any hypothetical continuation of the same batch to $m_0\le\min(\sqrt f,\mu f)$ steps,
\begin{equation}\label{averagebound}
 \sum_{\substack{l\le m_0\\l\ {\rm a\ power\ of\ two}}}
 \frac{1}{l}\sum_{j=1}^l W_j\le 1024\,\EE/f .
\end{equation}
\end{lemma}
\begin{proof}
Exchange the two sums. The reciprocal powers of two at least $j$ sum to at most $2/j$. Fix a parent copy and divide out its $E_{vD}$. The hop term in \eqref{zbound} contributes at most $4\sum_jJ_v/(fD)\le512/f$. The first step contributes at most $128/f+2/f^3$. The remaining width overhead is at most $5(1+\log m_0)/f^3$ by counting prefixes directly. Sum over the copies, which do not change during this calculation.
\end{proof}

\topic{Algorithm for one round}
Put $m_0=2^{\lfloor(\log f)/2\rfloor}$ and $s_0=1+\log m_0$. Begin with $\mu=3$ and $a=0$. Repeat while $\mu>0$:
\begin{enumerate}
\item Form $r$, construct the tables and compute $\EE$. Reset $d_0,k_0$ to zero in every domain and set $C=0$.
\item If $\mu f<m_0$, perform step one and take $l=1$. Otherwise, for $j=1,\ldots,m_0$, perform step $j$ and add its selected weight to $C$. Stop at the first power of two $j$ for which
\[
 s_0 C\le1024\, j f^2\EE,
\]
and take $l=j$.
\item Set $a\gets a+d_l^{\rm root}$ and $\mu\gets\mu-l/f$. Release the tables.
\end{enumerate}
Return $\lfloor a\rfloor$ coordinatewise.

\begin{proof}[Proof of Theorem~\ref{round} assuming Lemma~\ref{static}]
If no earlier test has passed, \eqref{averagebound} guarantees a passing prefix. No step past this prefix is performed. The root answer makes $q+\mu-l/f$ feasible after the update. The total number of performed steps is $3f$. In each batch the root increment lies in $[-lP/f,0]$ because $r$ is nonnegative and a minimizer is simple. Thus $-3P\le a\le0$ at exit. Since $q$ is integral, $a(v)\le a(x)+q_{xv}$ implies the corresponding inequality after flooring both potential values.

The passing prefixes together cost $O(B/\log f)$ in variable work, since their lengths sum to at most $3f$. Fewer than $m_0$ remaining single steps cost $O(B/\sqrt f)$ by Lemma~\ref{width}. There are at most $3f$ constructions of the tables. Each step has $O(f^3)$ blocks per scale. Summing the first three terms of \eqref{blockcost} over the scales and steps, including construction, gives the following deliberately loose upper bound for the whole round:
\begin{equation}\label{roundtime}
 O\!\left(B/\log f+ f^5PL(1+\log u)^3\right)
 =O\!\left(PLu/\log(2u)\right).
\end{equation}
Indeed $f^5\le u^{5/16}$ and $\log f=\Theta(\log u)$ asymptotically. This is where it matters that the descriptions can be built without paying the cost of their complete expansion.
\end{proof}

\division{Part II}{Constructing the window oracle}

\section{Spatial cuts at dyadic scales}\label{cuts}
We now prove Lemma~\ref{static}. The cost of assigning a vertex to an event will depend on its distance from the cuts on its path in a binary partition tree. We first bound the work of exposing vertices to cuts, then choose the thresholds, then convert the resulting distances to periodic descriptions. All lengths in this part refer to $\ell$.

\subsection{Truncated searches}
In a current induced set $X$, take a nonempty source set $S$, a dyadic radius $d$ and $T=4d$. We need forward coordinates $z$ with
\[
 z|_S=0,\qquad 0\le z\le T,\qquad z_y-z_x\le\ell_{xy}.
\]
A vertex with $z_v<T$ must have a walk from $S$ of length at most $z_v+T/64$. For a backward search use the reversed graph and negate the resulting coordinates for the cut. Population counts and radius tests in either direction use the unsigned values.

\begin{lemma}[Search cost]\label{search}
The first $b$ nonsources in nondecreasing coordinate order, or all nonsources below the cap if fewer, can be obtained in $O(1+|S|+b)$ time including cleanup. Unreported coordinates can be defined by continuing the same search.
\end{lemma}
\begin{proof}
For $T<1$ search only zero-length arcs and give all zero-reachable vertices coordinate zero, the rest $T$. Otherwise settle $S$ at zero. Starting at $i=\lceil\log|S|\rceil$, settle at most $2^i$ nonsources in group $i$ and use grid width
\[
 a_i=\max\left(1,\frac{T}{256\,\up\min(Q,2^i(i+1)^2)}\right).
\]
An unsettled vertex stores the smallest raw offer $z_x+\ell_{xy}<T$ from settled tails. Round the offer down to the grid for the queue key, retaining the smallest raw offer even for a tie. Rebuild from raw offers between groups. Finer grids cannot decrease keys and new offers are no smaller than the settling key. Thus settling keys are nondecreasing. Assign $T$ to all vertices left when the queue empties. If a head settles first, the coordinate inequality follows from the order; otherwise it follows from relaxation, including offers at or above $T$.

On the predecessor chain to a settled vertex each rounded offer loses less than one grid width, and width one is exact. Before the denominator saturates, summing the errors over all groups costs at most $T\sum_{i\ge0}(i+1)^{-2}/256$. Afterwards it costs at most $PT/(256Q)$. Their sum is less than $T/64$.

There are $O(\min(Q,2^i(i+1)^2))$ buckets in a group. Use an occupancy bit per bucket and an occupancy bit per word of these bits; each word holds $\Theta(L)$ bits. Scan the top words monotonically, allowing insertions into the current bucket. Within a word find the lowest set bit by the tables of Appendix~\ref{model}. Initialize lower words only on first use and clear touched entries. Scanning empty top words and clearing the top level cost $O(1+2^i(i+1)^2/L^2)=O(2^i)$ since $i=O(L)$. There are only $O(|S|+\text{number settled})$ offers by bounded degree. The rebuilding costs form a geometric sum, and the preparation of a partial final group is paid by the previous group or $S$.
\end{proof}

\topic{Two directions}
Run the searches alternately by numbers of settled vertices. Certify a count up to a radius only after exhausting its ties. If more than $3|X|/4$ vertices have been seen within $2d$, declare that direction heavy and suspend it. A light cut, specified below, in either direction ends both searches. The work is proportional to the winning search, since any suspended search was run in alternation. When both directions are heavy we can afford to finish both. Cut once in each direction at unsigned thresholds in $[2d,3d]$, using the restriction of the original backward coordinates on the two children for the second cut. The intersection of the two near sides has more than half the vertices. Stop it at this scale and recurse on the other sets. The stopped set has weak diameter at most $7d$ plus the weak diameter of $S$: both arms to $S$ cost at most $3d+T/64$ each. The sum of the sizes of all double-heavy domains at any scale is at most $2P$, by charging to these disjoint stopped sets.

\subsection{A reference partition}
Refine the leaves from scale $F=Q$ down to $1$, halving $F$ each time. A cut has a signed coordinate $z$ and a threshold $a$ different from all coordinates. Its high child precedes a reserved gap, followed by its low child. The section at $D$ retains the cuts born at $F\ge D$. A singleton stops immediately. A nonsingleton stopped at one scale is eligible for refinement at the next.

First build a shared reference tree. In each domain of size $n_X$ take a single source, $d=F/128$, $L_0=\up L$ and $A_0=64L_0^3$. Divide $[d,2d]$ into $A_0$ equal cells. In one direction let $x,y$ be the counts up to the inner and outer endpoints of a cell. Take the first cell with
\[
 y\le 3n_X/4,\qquad y-x\le x/(8L_0^2).
\]
Choose a tie-free threshold in its middle half. Each failed nonheavy cell gives multiplicative growth greater than $1+1/(8L_0^2)$. There cannot be $A_0$ such failures, since $(1+1/(8L_0^2))^{A_0}>P$. If both directions are heavy, in each direction take the first of $A_0$ equal cells in $[2d,3d]$ with increment at most $n_X/A_0$. Such a cell exists by summation. In both searches every failed cell consumes a new vertex, so there is no scan of a large empty grid. Thresholds can be taken on midpoints of a dyadic refinement finer than the coordinate grid.

The terminal reference cells $U_F$ have weak diameter at most $7F/128$. Each entrance into a light near child reduces the size to at most three quarters. The light search lists at most a constant times that child's size. Across all scales the total cost is $O(PL)$, including double-heavy calls.

\begin{lemma}[Reference stability]\label{reference}
Let $r_0(F)=d/(16A_0)$. At each reference cut mark the vertices within $2r_0(F)$ of its threshold. There are $O(P/L)$ marks, counted with multiplicity. If every ordered pair of a set has a full-graph walk of length at most $r_0(F)$ and the set meets two different reference cells at $F$, every member has been marked.
\end{lemma}
\begin{proof}
The marked vertices are in the increment of the chosen cell. Light cuts contribute $O(PL/L_0^2)$ and double-heavy cuts $O(PL/A_0)$. For the second assertion track the union of all the witnessing walks to its first split. Before the split the witnesses lie in the domain of the coordinate inequalities. Each member can reach and be reached from every witness vertex in length at most $2r_0(F)$ by going through a walk endpoint. Its coordinate is therefore within $2r_0(F)$ of the separating threshold. The birth scale there is at least $F$, so the marking radius is sufficient. No claim about the witnesses after this first split is needed.
\end{proof}

\subsection{Trees used by the algorithm}
Now build actual trees. In a domain $X$ take for $S$ the entire intersection of $X$ with the reference cell at $F$ having largest intersection. Set $d=F$. In a double-heavy call list the whole domain and use the middle half of $[2F,3F]$ for each threshold. The stopped intersection has weak diameter less than $8F$.

For a light cut, start at unsigned radius $a=F$. Let $M(a)$ be the count up to $a$, $x=M(a)$, and put
\[
 b=1+\lfloor\log(n_X/x)\rfloor,\quad Q_X=1+\lfloor\log(n_X/|S|)\rfloor,\quad
 \lambda=\up\min(Q_X,ub),\quad w_0=F/(64\lambda).
\]
Read $y=M(a+w_0)$. Suspend if heavy. If $y>2x$, increase $a$ by $w_0$ and continue; otherwise take the middle half of this interval as the candidate window. Each failed trial strictly decreases $b$, so the total advance including the final interval, divided by $F$, is at most
\[
 \frac1{64}\sum_{b=1}^{Q_X}\left(\frac1{Q_X}+\frac1{ub}\right)<1.
\]
Only the outer ball is listed. Reflect both coordinates and thresholds for the backward direction.

For a cut $x$ let its birth scale be $F_x$, its candidate window length $F_x/\Lambda_x$, and its list $M_x$ of size $m_x$. For a light cut the actual near size $Y$ lies between the inner and outer counts. Hence $m_x\le2Y$, $Y\le3n_X/4$ and
\[
 \Lambda_x=128\lambda=O(u\log(n_X/Y)),\qquad
 \Lambda_x=O(Q_X).
\]
An unlisted vertex is at distance at least $F_x/(2\Lambda_x)$ from the threshold. For double-heavy cuts $\Lambda_x=2$; use their total domain size, not a light-child estimate. The two second cuts may use different thresholds. Suppress empty children and contract unary cuts, preserving the stopping marks. Trial records for contracted cuts may be overcounted in upper bounds, but do not allocate decision arrays for them.

Put $U_x=\max(1,F_x/(16\Lambda_x))$. For each vertex the sum of $\log(n_X/Y)$ on entrances into light near children is at most $\log P$ by nesting. Thus in each tree
\begin{equation}\label{cutsum}
 \sum_x m_x=O(PL),\qquad \sum_x m_x\Lambda_x=O(B),\qquad
 \sum_x m_xF_x/U_x=O(B).
\end{equation}
Maintain domain member lists, intersections with reference cells, and buckets by intersection size. Initialize in $O(P)$ per scale. On splitting, move the smaller side to a new domain. Removing one vertex reduces the largest old intersection size by at most one. Build new buckets in time proportional to the moved size, clearing only touched temporary cell indices. If the listed side is larger than half, scanning the domain to find its complement is affordable. Each vertex moves $O(L)$ times over the tree. Search and maintenance together cost $O(PL)$ per tree, excluding the threshold decisions of Section~\ref{thresholds}.

\begin{lemma}[Unlisted ancestors]\label{unlisted}
Write $x\prec v$ when $x$ is an ancestor cut on the static path of $v$. Then
\begin{equation}\label{unlistedeq}
 H_{vD}=\max\bigl(\{1\}\cup\{D/U_x:x\prec v,\ F_x\ge D\}\bigr)
 \quad\text{satisfies}\quad \sum_{v,D}H_{vD}=O(B).
\end{equation}
\end{lemma}
\begin{proof}
Put $b_*=\lceil\log(8F/r_0(F))\rceil=O(u)$, independent of $F$. Let $B_F(v)$ be the block at entry to scale $F$, and $Y'$ the terminal block containing $v$ at scale $F/2^{b_*}$, using a singleton below scale one. If $v$ is never marked, Lemma~\ref{reference} gives $Y'\subseteq U_F(v)$ since its weak diameter is at most $r_0(F)$. Each domain on the path of $v$ at $F$ contains $Y'$, so its largest reference intersection has size at least $|Y'|$. The maximum $\Lambda_x$ on this part of the path is $O(1+\log(|B_F(v)|/|Y'|))$. Each decrease of log block size is counted at most $b_*+1$ times. For a marked vertex the crude bound $O(L)$ per scale costs $O(PL)$ over all such vertices. Finally $D/U_x\le16\Lambda_x D/F_x$ and $\sum_{D\le F}D/F<2$ over dyadic $D$. Summing first over $D$ proves the assertion.
\end{proof}
Traversing each section once, propagating the minimum ancestral $U_x$ and the leaf identifier, takes $O(PL)$ time per tree.

\section{Choosing thresholds deterministically}\label{thresholds}
Several trees will be available for each vertex. We penalize the earlier trees more heavily, but use them to limit the price of a poor cut in a later tree. The construction of tree $j$ uses only data already computed in earlier trees and along its current construction path.

\subsection{The budget at a vertex}
Build $J=\log^*P+2$ trees, where $\log^*$ counts iterates needed to reach at most one. Start with $a_{0,vD}=Q^6$. For a listed vertex at a cut $x$ let $\Delta_{xv}$ be its absolute distance from the threshold, and set
\[
 \widehat\Delta_{xv}=\dn\max(1,\Delta_{xv}),\qquad
 z_{xv}=\max(1,F_x/\widehat\Delta_{xv}).
\]
Here $z_{xv}$ denotes an inverse distance, not the search coordinate. In the current tree put
\begin{align*}
 Z_{vF}^2&=\sum_{x:F_x=F,\ v\in M_x}z_{xv}^2,\qquad
 A^*_{vD}=\up\max\left(1,\sqrt{\sum_{F\ge D}(D/F)^2Z_{vF}^2}\right),\\
 a_{j,vD}&=\min\{16a_{j-1,vD},\max(A^*_{vD},H_{vD})\},\qquad V_j=\sum_{v,D}a_{j,vD}.
\end{align*}
Compute $X_{vD}=Z_{vD}^2+X_{v,2D}/4$ with zero beyond $Q$. Round only on reading out $A^*$, not in this recurrence.

Before building the tree compute $b_{vF}=\sum_{D\le F}(D/F)16a_{j-1,vD}$ by doubling $F$. We have $\sum_{v,F}b_{vF}\le32V_{j-1}$. For one pair $(v,F)$ index the listings in construction order by $i$. Let $\Lambda_i$ denote the corresponding window parameter, $H_i=\up(\sum_{l\le i}\Lambda_l)$ and $c_i=\max(H_i,\up b_{vF})$. Define the continuous increasing function
\[
 g_i(z)=
 \begin{cases}
 z^2/H_i & z\le H_i,\\
 z & H_i<z\le c_i,\\
 \sqrt{c_i z}& z>c_i .
 \end{cases}
\]

\begin{lemma}[A threshold for two objectives]\label{threshold}
At a cut $x$ there is a deterministic choice taking $O(1+m_x)$ time such that, with $i=i(v)$ the current listing of each vertex,
\begin{equation}\label{twoscores}
 \sum_{v\in M_x}g_i(z_{xv})
 =O\!\left(\Lambda_x\sum_{v\in M_x}(1+\log(c_i/H_i))\right),
 \qquad
 \sum_{v\in M_x}\sqrt{z_{xv}/\Lambda_x}=O(m_x).
\end{equation}
\end{lemma}
\begin{proof}
Normalize the candidate window to $[0,1)$. All listed coordinates $y_v$ in these units, including those outside the window, belong to a common grid of mesh $2^{-d'}$ for $d'=O(L)$, by the dyadic search and window rules. Choose among the midpoints of the finest cells, so that there is no tie. If the list is empty use the middle of the window. Otherwise let $\rho$ be the mean of $1+\log(c_i/H_i)$ rounded up to a power of two.

Let $I_{vl}$ be the indicator that the level-$l$ half-open cells of $y_v$ and the trial midpoint have indices differing by at most one. A finer hit implies all coarser hits. Under a uniform choice the hit probability is at most $3\cdot2^{-l}$. Use as score
\begin{equation}\label{score}
 \sum_{v\in M_x}\sum_{l=1}^{d'} I_{vl}
 \left(g_i(\Lambda_x2^l)+\rho\Lambda_x2^{\lfloor l/2\rfloor}\right),
\end{equation}
rounding the square-root part of $g_i$ upwards to a power of two. In the three ranges of $g_i$, multiplication by $2^{-l}$ gives a geometrically increasing sequence, a constant sequence, and a geometrically decreasing sequence up to rounding. The middle sequence has at most $1+\log(c_i/H_i)$ terms. The mean score is $O(m_x\rho\Lambda_x)$. Keep at each bisection the half with smaller conditional mean.

If $z_{xv}>4\Lambda_x$, the normalized distance $e$ to the chosen midpoint gives a hit at $l=\min(d',\lfloor\log(1/e)\rfloor)$ with $z_{xv}\le4\Lambda_x2^l$. At the last grid level use $e\ge2^{-d'-1}$. Since $g_i(z)/z^2$ is nonincreasing, a factor four in the argument costs at most sixteen in the score. The second term of the score controls the square-root objective after division by $\rho\Lambda_x$. Smaller inverse distances contribute directly within the two bounds.

For clarity, conditional means do not require scanning all deeper levels. In a retained cell at level $k$, for $l>k$ the number of admissible level-$l$ cells is three minus the two indicators that an interior $y_v$ lies in the first or last subcell. For an exterior $y_v$ it is one precisely when it is in an adjacent exterior subcell, and zero otherwise. These predicates compare the finest-grid distances to the endpoints against $2^{d'-l}$, with equality assigned by the half-open convention. There are constantly many change indices, obtained by bit lengths. Multiply the counts by $2^{k-l}$. Splitting further by the three ranges and parity gives constant or binary geometric sums computable by shifts, products and additions. Include the newly fixed level when comparing halves. Delete a vertex permanently after its first miss and finish arbitrarily in the retained cell if the list empties. Each retained hit contributes at least $\rho\Lambda_x$ to the final score. The number of inspections is at most the initial list size plus the total number of hits, hence linear.
\end{proof}

\subsection{Summing over trees}
Fix $v,F$ and put $H'=\sum_i\Lambda_i$, skipping an empty list. Write $z_i$ for its inverse distances. Separate scales by the triangle inequality for the Euclidean norm and use $\min(a,\sum b_i)\le\sum\min(a,b_i)$ for nonnegative quantities. Within this list the norm of the terms $z_i\le H_i$ is bounded by
\[
 H'+\sum_{z_i\le H_i}z_i^2/H'\le H'+2\sum_{z_i\le H_i}g_i(z_i),
\]
because $H_i\le2H'$. The coefficients $D/F$ sum to less than two. For a larger term put $l=\log(F/D)$; then $16a_{j-1,vD}\le2^l b_{vF}$. Splitting the sum at the crossing of the two geometric sequences gives
\[
 \sum_{l\ge0}\min(2^l b_{vF},2^{-l}z_i)
 \le C\min(z_i,\sqrt{b_{vF}z_i})\le Cg_i(z_i)
\]
for an absolute $C$. Equations \eqref{cutsum} and \eqref{unlistedeq} thus yield $V_j=O(B+\sum g_i(z_i))$.

In the first bound of \eqref{twoscores}, the terms for $v,F$ are bounded by a right-endpoint sum with increments $\Lambda_i$ of a decreasing function. Their sum is at most a constant times
\[
 H'+\int_0^{H'}\log(1+b_{vF}/x)\,dx
 =O\!\left(H'(1+\log(1+b_{vF}/H'))\right).
\]
Use $1+b/x\le(H'/x)(1+b/H')$ on the interval. Sum with weights $H'$ using concavity of the logarithm, $\sum H'=O(B)$ and $\sum b_{vF}\le32V_{j-1}$. Increasing an absolute constant if necessary gives
\[
 V_j\le C_1B\bigl(1+\log(1+32V_{j-1}/B)\bigr).
\]
The first tree has $V_1/B=O(L)$. If $V_{j-1}/B\le C_2 y$ for $y\ge1$, the next ratio is at most $C_2\max(1,\log y)$ for a sufficiently large fixed $C_2$. Hence $V_J=O(B)$. The construction time still accounts for every tree.

\topic{Choosing a reference frequency}
Tree $j$ has age $i=J-j$ and multiplier $\alpha_j=2^i$. Unrolling the minimum gives
\[
 a_{J,vD}=\min_j\alpha_j^4\max(A^{*,j}_{vD},H^j_{vD}).
\]
The initial sentinel cannot win for large $P$: $z_{xv}\le Q$ and \eqref{cutsum} give $A^*=O(Q\sqrt{PL})$, while $H_{vD}\le Q$. Let $j_*=j_*(v,D)$ be a minimizing tree, breaking ties by index. Put
\begin{equation}\label{frequency}
 t=t_{vD}=\max(1,\dn(D/(64a_{J,vD}))),\qquad
 \sum_{v,D}D/t_{vD}=O(B),
\end{equation}
where the bound follows from $D/t\le128a_{J,vD}$. When $t\ge2$, writing $\alpha=\alpha_{j_*}$, all ancestors in the winning section have $U_x\ge64\alpha^4t$. On its listed ancestors,
\begin{equation}\label{square}
 \sum_{\substack{x\prec v,\ F_x\ge D\\v\in M_x}}
 \left(\frac{\alpha t}{\widehat\Delta_{xv}}\right)^2
 \le\left(\frac{\alpha t A^{*,j_*}_{vD}}{D}\right)^2
 \le\frac1{4096\alpha^6}.
\end{equation}
These bounds will control the number of occasions on which a vertex needs a finer period.

\section{Periodic descriptions}\label{beats}
Fix $D$. Process periods $h=D,D/2,\ldots,1$, writing $k=D/h$ for the frequency. All vertices start active. The construction at $h\ge2$ first gives a longer string for each tree. In Section~\ref{windows} we will retain just one interval of length $h$ from that string.

\subsection{The longer strings}
For tree $j$ use length $g=\alpha_j h$. Each cut $x$ has one integer parameter $b_x\in[1,8L]$ shared across all periods and scales in that tree. For each integer $0\le\tau<g$ descend the section at $D$. Denote by $z_x(v)$ the signed search coordinate and by $a_x$ the threshold of this cut.
\begin{enumerate}
\item If $64\alpha_j^2g>U_x$, call the cut high for this period and stop at its gap.
\item Otherwise put $s_0=\log(U_x/g)$, $C_h=4+4s_0$, and $b_h=\min(b_x,C_h)$, suppressing dependence on $x,j$. Form
\[
 z_x(v)-a_x-(\tau-g/2).
\]
Above $b_hg$ descend to the high child, below $-b_hg$ descend to the low child, and in between, including equality, stop at the gap.
\end{enumerate}
Reaching a section leaf is a success. Order all outputs recursively by high child, gap, low child. Call the output a color. The displayed comparison quantity cannot increase along a time increment at one vertex or along an arc with time increment at least its length. A descent always follows the static child since $b_h\ge1$. Thus until the first divergence the inequalities are valid for both points in a common domain. At divergence the color cannot go backwards. A high cut stops both points.

At a nonhigh cut $s_0\ge6+2i$ for age $i=J-j$, and $(4.5+4s_0)2^{-s_0}<1$. Here $U_x>1$, so every unlisted vertex is at distance at least $8U_x$ from the threshold and descends for the entire string. At any vertex the requirements to descend along its static path are one-sided inequalities in $\tau$. Success therefore occupies a single interval, possibly empty, and the successful leaf is unique.

If some tree succeeds throughout its longer string, retire the vertex after this period. Otherwise it remains active at the next period. At $h=1$ use singletons ordered by a topological order of the full graph of zero-length arcs. This graph is acyclic since $\ell(C)\ge|C|$.

\begin{lemma}[Few periods with success]\label{seven}
At most seven active periods per pair $(v,D)$ have any success, including the final singleton period when it is used.
\end{lemma}
\begin{proof}
If a tree succeeds at any time, each ancestor is nonhigh and has $\Delta_{xv}>(b_h-1/2)g$. On passing to $h/64\ge2$, every such cut remains nonhigh and $b_{h/64}\le b_h+24$. Since $(b_h+24.5)/64<b_h-1/2$ for $b_h\ge1$, the entire shorter string succeeds. This forces retirement after at most six further halvings. If the singleton period is reached earlier it terminates the process.
\end{proof}

\subsection{A signed objective for the cut parameters}
We choose the $b_x$ before determining activity. Process each tree in preorder. For each $(v,D,h)$ with $h\ge2$ follow a conservative version of the descent on its static path. Stop at the first high cut. At a nonhigh cut write $y=\Delta_{xv}/g$ and define three mutually exclusive indicators:
\begin{align*}
 Z&=\ind{y\le b_h-1/2},\\
 S&=\ind{b_h-1/2<y\le b_h+1/2,\ b_h<C_h},\\
 C&=\ind{b_h-1/2<y\le b_h+1/2,\ b_h=C_h}.
\end{align*}
Stop on $Z$; otherwise continue, even if only part of the string may descend. Put $I=Z+S+C$ and let $s$ count earlier occurrences of $S$ on this conservative path. With $t$ and $j_*$ from \eqref{frequency} define
\[
 M_0=k\min(1,(h/t)^2),\qquad
 R_j=k(t/h)^2\ind{j=j_*,\ h\le t}.
\]
At each cut minimize over the $8L$ possible parameters the sum over all arriving nonhigh records of
\begin{equation}\label{objective}
 \alpha_j^{-1}\big((1+s)M_0(S-2Z)+kC\big)+R_j I .
\end{equation}
Only after choosing a minimizer do we update counts and stop flags.

\begin{lemma}[Weighted number of changes]\label{changes}
Let $n_j,c_j,i_j$ be the counts of $S,C,I$ on the conservative path for $(v,D,h)$ in tree $j$. For the final singleton period set the counts to zero. Then
\begin{equation}\label{weighted}
 \sum_{D,h} k\sum_{v\ {\rm active}}
 \left(1+\sum_j\frac{n_j+c_j}{\alpha_j}\right)=O(B).
\end{equation}
\end{lemma}
\begin{proof}
For comparison only, use an integer $b$ with $\Pr(b\ge l)=2^{1-l}$ for $1\le l\le8L$ and zero thereafter. The cap is at most $4+4\log Q\le8L$. If $S$ holds for one value of $b$, the next value gives $Z$. The probability of the former value is at most twice that of the latter. Thus the signed term in \eqref{objective} has nonpositive conditional mean for every fixed preceding history.

For a listed pair $(x,v)$ the expected charge from $kC/\alpha_j$ summed over $D,h$ is at most
\[
 \sum_{s_0\ge6+2i}\frac{2F_x}{\alpha_j h}\,2^{1-C_h}
 =O(2^{-i}F_x/U_x).
\]
Indeed $h=U_x/(\alpha_j2^{s_0})$ and $\sum_{h\le D\le F_x}D/h\le2F_x/h$ over dyadic $D$. For unlisted vertices there is no charge. Equation \eqref{cutsum} and summation over ages give $O(B)$.

For the minimizing tree and $2\le h\le t$ there is no high ancestor by \eqref{square} and the preceding lower bound on $U_x$. An occurrence of $I$ needs $b\ge\Delta_{xv}/g-1/2$. The geometric tail gives
\[
 \Pr(I)\le C'\left(\frac{\alpha_j h}{\widehat\Delta_{xv}}\right)^4,\qquad
 R_j\Pr(I)\le C'\frac{D}{t}\frac{h}{t}
          \left(\frac{\alpha_j t}{\widehat\Delta_{xv}}\right)^4 .
\]
For the first estimate use the exponential tail bounded by an inverse fourth power; distances below one are covered by the constant. Sum over ancestors using \eqref{square}, over $h$ by a geometric series, and over $(v,D)$ by \eqref{frequency}. The cost is again $O(B)$. These are upper bounds on conditional means for arbitrary earlier decisions. Summing the actual minima is therefore valid without an independence assumption.

There is at most one $Z$. The total of $(1+s)(S-2Z)$ on a path is at least $n_j(n_j+1)/2-2(1+n_j)\ge n_j^2/4-5$. Since $\sum_h M_0=O(D/t)$ and $\sum_j1/\alpha_j<2$, we obtain
\begin{equation}\label{preweighted}
 \sum_{D,v,h\ge2,j}
 \left(\frac{M_0(1+n_j^2)+kc_j}{\alpha_j}+R_j i_j\right)=O(B).
\end{equation}
For $h\ge t/2$ we have $M_0\ge k/4$. For an active vertex at $h<t/2$, its minimizing tree at $2h$ had an occurrence of $I$: otherwise all ancestors would have passed the entire string, forcing retirement. Thus $k(t/h)^2=8R_{j_*}(2h)$ is paid for by the preceding period. Use $kn_j\le M_0n_j^2+k(t/h)^2$ in this range and sum $1/\alpha_j$ first. At $h=1$ with $t\le2$ charge directly to $D/t$. This proves \eqref{weighted}.
\end{proof}

\subsection{Construction without scanning all periods at each vertex}
For each tree and each dyadic $h$ traverse the tree once, propagating the first high cut to each vertex. If its birth scale is below $D$ it is not present in the section; all subsequent cuts are then absent as well. This costs $O(PL)$ per tree. At nonhigh cuts we need records only for
\[
 \Delta_{xv}\le(4.5+4s_0)g .
\]
Here $U_x=F_x/(16\Lambda_x)$ and
\[
 2^{s_0}\le (4.5+4s_0)z_{xv}/(16\Lambda_x).
\]
For $l=1+\max(0,\log(z_{xv}/\Lambda_x))$ it suffices to enumerate $6+2i\le s_0\le16+2l$: beyond this range the exponential exceeds the displayed linear factor times $2^{l-1}/16$. Recover $h=U_x/(\alpha_j2^{s_0})$ and filter. Each such $h$ has at most $O(1+i+\log\Lambda_x+s_0)$ eligible scales $D$, since $h\le D\le F_x$. The second bound in \eqref{twoscores} gives $\sum_{v\in M_x}l^2=O(m_x)$ because $(1+\log z)^2=O(\sqrt z)$ for $z\ge1$. The total candidate count in one tree is therefore
\[
 O\!\left(\sum_x m_x(1+i+\log\Lambda_x)\right)
 =O(PL(1+i+\log(2u))).
\]
The last step uses concavity with \eqref{cutsum}, padding the weight to a constant times $PL$ with $\Lambda=1$ if necessary.

Radix-sort by tree, $h,D$, vertex and cut preorder. Link the records for each nonempty path and bucket them back by cut. Discard records below the first high cut. Each incoming record gives only constantly many changes in \eqref{objective} as the trial parameter varies. In fact put
\[
 b_1=\max(1,\lceil y-1/2\rceil),\qquad b_2=\max(1,\lceil y+1/2\rceil).
\]
There is a possible split for $b_1\le b_h<b_2$ and a full stop for $b_h\ge b_2$. Cap the trial value $b_h$, not these two boundaries: a boundary above the cap is never reached. Accumulate interval differences and scan $8L$ values per genuine cut. Each contracted binary tree has at most $P-1$ such cuts. Counts and stopping flags for later records are updated after this scan.

To form the actual longer string, intersect the surviving interval of times successively with each descent half-line. Give the removed part the color of the current gap. A full stop or a high cut takes the remaining interval. There are at most $n_j+c_j$ internal breakpoints. Missing nonhigh records pass all times. The stored first high cut and leaf identifier handle a path without any records.

Scan periods in decreasing order, inserting the new pairs with $D=h$ and stably retaining just the active pairs for the next period. If a pair has $a$ active periods, their frequencies sum to $2^a-1$. Equation \eqref{weighted} and concavity therefore give $O(PL\log(2u))$ active triples $(v,D,h)$ in total. Including all trees, untrimmed strings, sorted record lists and cleanup, the preparation time and space are
\begin{equation}\label{preptime}
 O\big(PL(J^2+J\log(2u))\big).
\end{equation}
In particular, conservative records can be prepared before activity is known without instantiating all vertex--period pairs.

\section{Window queries and request multiplicity}\label{windows}
Process $D$ in increasing order. For $D=1$ take the singleton order and $A_{v1}=E_{v1}=1$. For $D>1$ the weights $w_v=E_{v,D/2}$ have already been computed. It is important that the weights measure the work at the finer scale, not merely the number of vertices in the current host.

\subsection{Choosing translations}
Fix $D$, an active period $h\ge2$ and a tree $j$. Partition the longer string into $\alpha_j$ disjoint intervals of length $h$. Let $a'_j$ be the total number of internal breakpoints in the longer strings of active vertices, and $Y_j$ the active vertices having at least one successful time in this tree. At each vertex success has at most two endpoints. Choose one common interval for this tree, period and scale with
\begin{align*}
 \text{number of internal breakpoints}&\le 4a'_j/\alpha_j,\\
 \text{total $w_v$-weight of internal success changes}
 &\le (8/\alpha_j)\sum_{v\in Y_j}w_v .
\end{align*}
At most a quarter of the intervals violate either individual bound by summing over intervals. A zero total makes its condition automatic. Count by bucketing the internal breakpoints and ignore changes at the interval boundaries. Trying all interval indices adds $O(2^J L^2)$ over all trees and scales, absorbed by \eqref{preptime}. Different trees can choose different translations; each coordinate comparison uses the same translation for the two vertices being compared.

For one vertex and period take the union of all retained breakpoints. Apply simultaneous changes together. Where there is a success, choose the least-index successful tree. Request this vertex from the leaf of that winner, not from all successful leaves. A request at this period is allowed even if later hidden by a coarser period. Store whether the segment terminates, its winning leaf if any, and the index of the vertex in the corresponding request. These records are computed once by a sorted sweep with a bit mask of successful trees. At the singleton period there is no subproblem.

Let $a_{vh}$ be one plus the sum of the retained internal breakpoint counts for $v$ over trees at this $D,h$, before taking the union. Use one for the singleton period. Define
\begin{equation}\label{AE}
 A_{vD}=\sum_{h\ {\rm active}}a_{vh},\qquad
 E_{vD}=\sum_{h\ {\rm active}}(D/h)a_{vh}.
\end{equation}
The first translation bound and Lemma~\ref{changes} give $\sum_{v,D}E_{vD}=O(B)$. Also $E_{vD}/D\le A_{vD}$. These are explicit integer counts, not unobservable upper bounds.

\begin{lemma}[Request cost]\label{multiplicity}
The parent multiplicities in \eqref{mass} preserve the bound on $E$ and increase the unweighted description size by at most a factor $7J+1$.
\end{lemma}
\begin{proof}
Within one period a vertex has at most one initial winner. A new winner can appear only at a success change in some tree. A successful vertex always reaches the same leaf of a given tree. The weighted total of distinct winning requests at this period is at most
\[
 \sum_{v\in\bigcup_jY_j} w_v+
 8\sum_j\alpha_j^{-1}\sum_{v\in Y_j} w_v
 \le17\sum_{v\in\bigcup_jY_j}w_v .
\]
By Lemma~\ref{seven} a vertex belongs to such a union at most seven times. Allowing a count of one at vertices with no requests gives
\[
 \sum_v p_{v,D/2}E_{v,D/2}\le120\sum_v E_{v,D/2},\qquad
 p_{v,D/2}\le7J+1.
\]
At the root $p_{vQ}=1$. By \eqref{preptime} the sum of the $A_{vD}$ is $O(PL(J^2+J\log(2u)))$ even before trimming the strings. Since $J=O(1+\log u)$ this proves \eqref{mass}. In each leaf use only the union of requested vertices; radix sorting removes duplicates and gives all the pointers. The fictitious copies for missing requests need no storage.
\end{proof}

\subsection{Order and enumeration}
At period $h$ use the tuple of translated colors in tree-index order, compared lexicographically. If there is a winner, terminate the key at this tuple. Otherwise append the index of the half-period containing the time, then use the tuple for $h/2$ within that half. Equal tuples have identical success states and, upon success, identical winning leaves. If no tree succeeds the vertex necessarily remains active for the finer period. At $h=1$ terminate with the topological singleton order. Prepend the period number of the entire $D$-table.

Within a common period every color is nondecreasing on allowed vertex--time transitions. A strict comparison settles the order. If the tuples tie without success, the half-period index either increases or the two times stay in the same half, where the argument repeats. At $h=1$ an arc staying in the same time slot has length zero, so the topological order applies. This proves both monotonicity requirements. Each terminal key has one host, of weak diameter at most $8D$ or a singleton, as required.

\begin{proof}[Proof of Lemma~\ref{static}]
The construction and multiplicities have been accounted for above. To answer a query, read only the $O(1+w'/h)$ translated periods meeting the requested integer interval at each active $h$. Include period and half-period boundaries, the starting state in the window, and every change in a retained string. The boundaries of the next finer periods implement the half-period indices whenever they are needed. Sort the records of all parent copies by copy identifier and time and merge coincident changes. A mask of currently successful periods gives the coarsest success and its stored request pointer; alternatively, by Lemma~\ref{seven}, at most seven periods can ever have success. Every segment between consecutive changes has constant conceptual key, without an explicit sort of the keys. The number of records and the work per copy are at most a constant times
\[
 \sum_h(1+w'/h)a_{vh}= A_{vD}+w'E_{vD}/D.
\]
Batch radix sorting costs another $O(P)$ once at this scale. All time indices used by the algorithm are polynomially bounded; for a window with a different origin it suffices to reduce the origin modulo $D$ and use relative period numbers. No complete table has been generated.
\end{proof}

\section{Total complexity and limitations}\label{total}
\begin{proof}[Proof of Theorem~\ref{main}]
Lemma~\ref{static} discharges the hypothesis of the proof of Theorem~\ref{round}. Proposition~\ref{outer} now gives the claimed weight-dependent time, including the recovery of the tree. For $W\le n^c$, we have $\log(2PW_-)=O_c(\log(2n))$, $P=O(\min(m,n^2))$, $L=O(\log(2n))$ and $u\le\log\log(4n)+O(1)$. The function $x/\log(2x)$ is increasing for sufficiently large $x$; bounded $x$ contributes a constant. Substitution yields
\[
 T(n,m)=O_c\!\left(n+
 m\frac{\log^2(2n)\log\log(4n)}{\log\log\log(16n)}\right).
\]
For all sufficiently large $n$ and all $m\ge n-1$, division by $m\log^2 n\log\log n$ gives a bound $C_c/\log\log\log(16n)$ independent of the density and the actual weights. This tends to zero.
\end{proof}

The storage for inputs, outputs and working memory is $O(n+m+PLu/\log(2u))$ words. Each block releases its sorting workspace, queues and segment graph. A batch retains the compact descriptions, request lists and successive local solutions; these all fit in the time bound for one round. Nothing from a previous batch is needed except the full-graph potential and surcharge.

The algorithm needs access to the integer representation of weights. Its use of dyadic rounding, buckets and final residue avoidance is not an addition--comparison algorithm on real weights. The bound also does not imply $O(m\log^2 n)$ for $m\ge n-1$: the quotient $\log\log n/\log\log\log n$ is unbounded. The constants and small-size fallback in this proof are for an asymptotic bound; no empirical performance claim is intended.

\clearpage
\appendix
\section{Computational model and implementation details}\label{model}
\topic{Words}
Use random access with words of $\Theta(\log(2+n+m+W))$ bits and constant-word representations of fixed polynomial magnitudes. The operations needed are addition, subtraction, comparison, shifts, Boolean operations and indirect access. Under Theorem~\ref{main} the word length is $\Theta_c(\log(2+n+m))$. All nontrivial table operations after the outer rescaling are on $O(\log(2P))$-bit values, up to constant factors. In the outer reduction $J_0$ and $a$ are powers of two, so products and divisions involving the input weights are shifts with the indicated rounding. The initial scale can be found by doubling in $O(\log(2PW_-))$ time.

\topic{Small integer primitives}
For sufficiently large $P$ split an $O(\log P)$-bit integer into a constant number of chunks of at most $\lfloor(\log P)/4\rfloor$ bits. Tabulate chunk products row by row using addition; the cost is $O(P)$ or less. Shift and add the constant number of partial products. Bit length and the position of the lowest set bit use analogous chunk tables. A rounded power of two above a positive ratio needs only a bit-length difference and a shifted comparison. Rounded square roots of powers of two use exponent parity. The least power of two above a general square root follows by comparing its squared guess with the input. The iterated-log count can be computed with successive ceiling binary logarithms.

\topic{Rational quantities}
All grid denominators are powers of two of polynomial magnitude. Sums use the finest common dyadic denominator, not a product of the denominators. In Section~\ref{thresholds} the grid depth is $O(L)$, and the powers from conditional averaging have this same bit bound. The reciprocal powers in the signed objectives are also dyadic. The quantity $16^JQ^6$ is polynomial in $P$. Every local price is a multiple of $1/f$, and rebuilding never changes that denominator. With $b=iD/f^3$, the comparison \eqref{test} can be made as
\[
 jf^2(f s_v)\le(i+1)D-f^3T^0_v.
\]
Infinite labels have a separate flag. All finite intermediates used in these comparisons, the segment graph and the sorting passes have polynomial magnitude.

\topic{Batched operations}
Sort a constant number of polynomially bounded fields by stable radix passes in a power-of-two base between $P$ and $2P$; this costs $O(P+b)$ for $b$ records. Signed fields are shifted into a known nonnegative range. Bucket scans across unrelated local searches are shared only when the graphs have disjoint copy identifiers. Sparse temporary arrays are cleared by lists of touched entries. The initialization of the graph-wide tables and the zero-arc topological order uses $O(P)$ work per construction, included in the bounds.

\section{Provenance and verification}\label{provenance}
The research and the text were produced primarily with AI assistance. OpenAI GPT-6.3 Astra, coordinated through the omp environment, was used for algorithm design, mathematical derivations, attempts to construct counterexamples, internal proof checks, and manuscript preparation. The research drew on earlier project notes on integer scaling and ordered decompositions. The present version gives the arguments it uses rather than requiring access to those notes.

Separate AI sessions reconstructed the selection test from the local problem and checked the stopping and multiplicity arguments. One issue raised in those checks is that a weight which exists only in an amortized analysis cannot be used by an online stopping rule. Equations \eqref{mass} and \eqref{AE} specify what must be computed before a batch starts. These checks do not constitute external peer review or a machine-checked formal proof.

\clearpage
\phantomsection
\end{document}